\documentclass[11pt,a4paper]{article}
\usepackage[left=24mm,right=24mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{titlesec}
\definecolor{ink}{HTML}{105559}
\definecolor{muted}{HTML}{466471}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Two deterministic bounds on the limiting expected rank in Robbins' problem},pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.0ex plus 0.5ex}{.7ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus 0.5ex}{.6ex}
\setlist{nosep,leftmargin=1.6em}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\numberwithin{equation}{section}
\title{Two deterministic bounds on the limiting expected rank in Robbins' problem}
\author{Wentao Meng (contributor)}
\date{15 December 2026}
\begin{document}
{\noindent\small\color{muted} OPTIMAL STOPPING \enspace / \enspace RESEARCH PREPRINT\hfill 15 December 2026\par}
\vspace{0.7em}
{\noindent\LARGE\bfseries Two deterministic bounds on the limiting expected rank in Robbins' problem\par}
\vspace{0.55em}
{\noindent\color{ink} Wentao Meng, contributor \hfill \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}\par}
{\noindent\color{ink}\rule{\linewidth}{.7pt}\par}

\begin{abstract}
Let $v$ be the limiting optimal expected rank for the compulsory selection of one of $n$ independent uniform observations without recall. We give computer-assisted bounds $2.23227310955923<v\le2.3127350390849$. To bound the improvement available to any stopping rule over a reference threshold, we impose forced acceptance in a low region, charge separately for this modification, and integrate the remaining decision losses using compound Poisson resolvents. The upper bound comes from an explicit full-history rule evaluated in order of increasing height. Integer residuals certify upper solutions of the resolvent equations. A positive series with outward rounding bounds the policy risk. Both calculations can be reproduced from the accompanying Python files.
\end{abstract}

\noindent{\small\textbf{Provenance.} This work was primarily generated with OpenAI Codex, which developed the mathematical arguments, prepared the manuscript and worked on the computational checks. A human has checked and understood some parts of the contribution. The results have not been externally refereed.}\par

\section{Setting and results}
One observes $n$ independent uniform scores on $[0,1]$ in sequence, must select a score on arrival and takes the last if necessary. Full information includes all observations so far. Loss is rank among all $n$ scores, with rank one for the smallest. Let $v_n$ be the optimal expected loss and $v=\lim_n v_n$. See \cite{bf,gnedin} for the finite problem and Poisson framework. On the unit intensity Poisson strip $[0,1)\times[0,\infty)$ we observe points $(t,y)$ chronologically. An admissible rule selects one point almost surely and pays one plus the number of points on the whole strip with smaller height. We recall the equivalence below.
\begin{theorem}
Under the finite calculations specified in this paper and reproduced by its ancillary files,
\[
 2.23227310955923<v\le2.3127350390849.
\]
\end{theorem}
A recent lower bound in \cite{mt} addresses all sufficiently large finite horizons by a different relaxation. Simulated intervals in \cite{meng,maz} involve sampling uncertainty. Here the two inequalities are deterministic and concern the limiting value. The upper inequality bounds the risk of a particular strategy. The lower inequality must hold against arbitrary strategies.

\section{A forced region and a comparison policy}
Write $s=1-t$, $\rho=(1-s)/s$, $x=sy$ for the current scaled height, and $w_i=sz_i$ for earlier heights $z_i$. Use as reference the first $x\le2$. In a fresh unit strip this policy survives to remaining time $r$ with probability $r^2$. Conditional on stopping at $r$ its height is uniform on $[0,2/r]$, so the height tail is
\[
 P(w)=\begin{cases}1-w/3,&0\le w\le2,\\ 4/(3w^2),&w>2.\end{cases}
\]
Its expected rank is $7/3$. The selected point and future lower points contribute $1+\int_0^2x\dd x/2=2$. Earlier lower points have conditional mean $\int_r^1(x/r-2/u)_+\dd u$. Its integral against $2r\dd r\,\dd x/2$ is $1/3$, by first integrating $0<r<xu/2$. By time-height scaling the conditional cost of starting this policy is
$J(s)=7/3+\sum_iP(w_i)$. The cost of rejecting the current point and using the reference minus immediate expected cost is
\begin{equation}\label{D}
 D=4/3+P(x)-x+\sum_i(P(w_i)-\ind_{\{w_i<x\}}).
\end{equation}
The sums are absolutely integrable for fixed $s>0,x<\infty$, since $\int_0^\infty P=2$.

\paragraph{Equivalence with the finite limit.}
Write $v^\circ$ for the Poisson infimum. The cell-minimum embedding of \cite{gnedin} gives $v_n\le v^\circ$: divide time into $n$ equal cells and use the minima, transformed by their exponential distribution function, as independent uniforms. Complete each cell conditionally when its score is observed, and select the minimum of the cell where the Poisson rule stops. Its rank among minima is no larger than that paid in the strip. Auxiliary independent randomization cannot reduce the finite infimum.

For the reverse bound, read successive points of height at most $H=n+n^{3/4}$, dividing heights by $H$. Use an optimal $n$-score rule on the first $n$ such marks, switching to the reference policy if still active at time $1-\delta$ with $\delta=n^{-1/4}/4$. The probability of fewer than $n$ such arrivals by the switch is bounded by $\exp(-c\sqrt n)$ for large $n$, by the Poisson lower tail. The switch cost tends to zero in expectation on this event by Cauchy--Schwarz: the unconditional second moment of $J(\delta)$ is $O(\delta^{-2})$, by $\int P^2\le\int P$. For the main case, extend arrivals beyond the strip as necessary to define $n$ uniforms independent of arrival times. If the selected uniform is $X$, then $n\E X\le2v_n+8$. Indeed $\{nX>z,\ \text{rank}\le z/2\}$ requires fewer than $z/2$ of the uniforms below $z/n$, with probability at most $\exp(-z/8)$ for $0\le z\le n$. Integrate these tail bounds. The expected rank contribution from any arrivals beyond the first $n$ is bounded by $\E X\cdot\E(N-n)_+=O(n^{-1/4})$, with $N$ Poisson of mean $H$, since $v_n\le7/3$. Thus $v^\circ\le v_n+o(1)$ and we write $v$ for both values in the limit.

\subsection{Forcing a low acceptance}
Let $a=1/4$, $b_s=1+as$. Override any rule still active at the first $x\le b_s$, forcing it to accept. If originally rejecting, its subsequent selection has expected rank at least $v$ within the fresh future. For each existing height with scaled value $w$, the probability of no future point below it is $\ee^{-w}$, in which case it contributes to rank. Applying this also to the current point bounds the conditional cost increase by
\[
 C_v=\left[1+x-v-\ee^{-x}+\sum_i(\ind_{\{w_i<x\}}-\ee^{-w_i})\right]_+ .
\]
Define $C_c$ by replacing $v$ with $c$. Let $H_s$ be the event of no low point before $t$. It has probability $sr_s$, with $r_s=\ee^{-a(1-s)}$. Under this conditioning the scaled past is Poisson with nondecreasing intensity
\begin{equation}\label{density}
 \lambda_s(w)=\rho-g_s(w),\qquad
 g_s(w)=\frac1s\int_s^1\ind_{\{w<s/u+as\}}\dd u .
\end{equation}
In particular $g_s$ vanishes for $w\ge b_s$. With $\E_s$ for conditional expectation put
\begin{align*}
 L(c)&=\int_0^1r_s\int_0^{b_s}\E_s C_c\dd x\dd s,\\
 M&=\int_0^1r_s\left[\int_{b_s}^2\E_s(-D)_+\dd x+
 \int_2^\infty\E_s D_+\dd x\right]\dd s .
\end{align*}
We claim
\begin{equation}\label{basic}
 7/3\le v+L(v)+M .
\end{equation}
The expected cost of forcing is at most $L(v)$ by the Poisson summation formula. Indeed, the insertion intensity $\dd t\dd y=\dd s\dd x/s$ is multiplied by $sr_s$, and charging every history satisfying $H_s$ can only increase the bound.

For the modified rule let $I$ indicate survival just before an arrival and $A$ its decision to accept. Relative to the reference its expected improvement is
\[
 \E\int I(A-\ind_{\{x\le2\}})D\,\dd t\dd y .
\]
First restrict to $t\le1-\epsilon$ and use the reference thereafter. Follow $J$ until stopping, replacing it then by the immediate conditional rank. Upon rejection $J$ jumps by $P(x)$, upon acceptance by $P(x)-D$. For the reference itself the derivative plus the integrated jump vanishes by conditional expectation. Subtract these identities and compensate the jumps by integrating over inserted points. For fixed $\epsilon>0$, $P$ and its derivative in time are absolutely integrable over height. Acceptance terms are integrable by finite expected rank, the bound on the selected height below, and the integrability of the past sum of $P(\epsilon z_i)$. In the low region the two decisions agree. The remaining possible improvements are bounded by $(-D)_+$ and $D_+$ respectively, and $I\le\ind_{H_s}$.

To remove the cutoff take any original rule with finite expected rank. The modified one has finite cost since $L(v)$ is finite by the bounds below and Lipschitz continuity. For the count $N_y$ below height $y$ on the strip, both $\sup_y(y/2-N_y)_+$ and $Z=\sup_y(N_y-2y)_+$ are integrable by summing Poisson tail bounds at integer heights. Thus the selected height $Y_*$ is integrable and integration by parts gives $J(s)\le7/3+4/s+Z$. Conditional on survival, the probability of no future point below $1/s$ is $\ee^{-1}$. Hence survival probability is bounded by $\ee\,\Pp(Y_*\ge1/s)=o(s)$. The expected cost of switching on surviving paths tends to zero. Taking the infimum proves \eqref{basic}.

Finally $(sr_s)'=r_s b_s$, so $\int_0^1r_s b_s\dd s=1$. Thus $L$ is nonincreasing and $1$-Lipschitz, and $c+L(c)$ is nondecreasing. We use $c=2.231$. Once $c+L(c)+M<7/3$ is verified, \eqref{basic} yields $v>c$ and then
\begin{equation}\label{lower}
 v\ge7/3-L(c)-M .
\end{equation}

\section{Dominating the losses by homogeneous Poisson sums}
Write $U=1-P$. For fixed $\rho$ let $W_i(h)$ be the expectation of the positive part of $h$ plus the two Poisson sums in row $i$ below, both of intensity $\rho$ and independent, even in overlap regions. Entries specify signed jumps as functions of $w$ and their integration ranges.
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule
$i$&Range&Positive&Negative\\
\midrule
0&$0\le x\le1$&$1-\ee^{-w},\ [0,x]$&$-\ee^{-w},\ [d_x,\infty)$\\
1&$x=1+sz,\ 0\le z\le a$&$1-\ee^{-w},\ [0,1+z]$&$-\ee^{-w},\ [1,\infty)$\\
2&$1\le x\le2$&$U(w),\ [0,x]$&$-P(w),\ [x,\infty)$\\
3&$2\le x\le8$&$P(w),\ [x,\infty)$&$-U(w),\ [0,x]$\\
\bottomrule
\end{tabular}
\end{center}
Here $d_x=1+a$ for $x<1/2$ and $d_x=x$ otherwise.

\paragraph{Rows 2 and 3.}
For $x\ge b_s$ restore the deleted points of intensity $g_s$. In $D$ each restored jump is $-w/3$, and its total mean magnitude is
\[
 \gamma=\frac13\int w g_s(w)\dd w
 =\frac{1-s}{6}+\frac{as}3\log(1/s)+\frac{a^2s(1-s)}6.
\]
It lies between $(1-s)/6$ and $(1-s)(1+a)^2/6$ by $s\log(1/s)\le1-s$. Adding an independent centered sum increases convex expectations. Put
\[
 h_2=x-4/3-P(x),\quad k_2=h_2-1/6,\quad h_3=-h_2,\quad k_3=h_3+(1+a)^2/6 .
\]
Using the respective bounds on $\gamma$ and convex interpolation, the two positive parts in $M$ are bounded in expectation by
\begin{equation}\label{interp}
 sW_i(h_i)+(1-s)W_i(k_i),\qquad i=2,3 .
\end{equation}
Row 2 may now extend down to 1 by nonnegativity.

\paragraph{Rows 0 and 1.}
Since $s/u+as\le s(1+a)/u$, \eqref{density} gives $g_s(w)\le((1+a)/w-1)_+$ and
\[
 \int_x^\infty \ee^{-w}g_s(w)\dd w\le\ee^{-x}(1+a-x)_+^2/(2x)\qquad(x>0).
\]
For $x<1/2$ discard negative jumps between $x$ and $1+a$. Otherwise restore the negative jumps with centering, and in both cases restore all positive jumps. This gives $\E_s C_c\le W_0(h_0)$ with
\[
 h_0=1+x-c-\ee^{-x}+\ind_{\{x\ge1/2\}}\ee^{-x}(1+a-x)^2/(2x),
\]
where the correction is zero at $x=0$. In row 1 restore positive jumps and centered negative jumps at a correction cost of at most $a^2/(2\ee)$. Before extending the ranges the homogeneous sum has mean $\rho(x-1)$, which added to $1+x$ gives $2+z$. Extend both centered sums to the ranges in the table. Their uncentered mean per unit intensity is $\mu_z=z+\ee^{-1-z}-\ee^{-1}\ge0$. Using $-\ee^{-1-sz}\le-\ee^{-1-z}$ gives
\[
 \E_s C_c\le W_1(h_1-\rho\mu_z),\qquad h_1=2+z-c-\ee^{-1-z}+a^2/(2\ee).
\]
Here $\dd x=s\dd z$, producing an additional factor $s$.

\paragraph{The tail beyond 8.}
In the extended row 3 both intercepts are at most $2-x$, the sum has mean $-\rho(x-2)$, and the integral of squared jumps per unit intensity is at most $10/27+x-2$ since $\int_0^2U^2=8/27$ and $\int_2^\infty P^2=2/27$. Positive jumps are at most $1/48$. For $\theta=3/2$ and $w\le1/48$,
\[
 \ee^{\theta w}-1-\theta w\le\theta^2w^2/[2(1-\theta/144)]
\]
by the quadratic Taylor upper bound on the negative axis and the series on the positive axis. Since $\theta(x-2)\ge\theta^2(10/27+x-2)/[2(1-\theta/144)]$, the Poisson exponential formula bounds each exponential moment including the intercept by $\ee^{-\theta(x-2)}$. Use $u_+\le\ee^{\theta u}/\theta$ to bound this tail by $4\ee^{-9}/9$.

\section{The two integrations}
Bound $r_s$ above by $\sum_{i=0}^3 p_i s^i$ where
\[
 (p_0,p_1,p_2,p_3)=
 \left(r,ar,a^2r/2,1-r(1+a+a^2/2)\right),\quad r=\ee^{-a}.
\]
Indeed in $r\ee^{as}$ every power from the third onwards is at most $s^3$. The coefficients are nonnegative and sum to one. In rows 0 and 1 retain the true conditional expectations for the height quadrature, using their homogeneous upper bounds only for tail estimates and at the final nodes. In rows 2 and 3 use \eqref{interp} already.

\subsection{Mixing exponential times}
For weights $s^j(1-s)^l\dd s$ the change to $\rho=1/s-1$ gives
\begin{equation}\label{mix}
 \frac{\rho^l\dd\rho}{(1+\rho)^{j+l+2}}=
 \int_0^\infty\frac{u^{j+l+1}\ee^{-u}}{(j+l+1)!}
 \ee^{-u\rho}\rho^l\dd u\dd\rho .
\end{equation}
Conditional on $u$, normalizing the $\rho$ kernel gives a sum of $l+1$ independent exponentials of rate $u$, leaving outer weight $\ee^{-u}l!u^j/(j+l+1)!$. Only $l=0,1$ occur.

To bound the height integrals for fixed $\rho$, center both sums and extend the positive and negative ranges independently to their respective unions across the row. For each height the extra centered terms are independent, increasing expected positive part. The resulting centered variable $Z$ is common to the row. Use
\[
 \int_0^\infty\E(d+Z-ct)_+\dd t\le(d^2+\E Z^2)/(2c),\quad c>0,\quad\E Z=0.
\]
\begin{itemize}
\item Rows 2 and 3 have means including intercepts at most $1/3-(1+\rho)(2-x)$ and $-(1+\rho)(x-2)$ respectively. The extended variances are at most $17\rho/27$ and $(6+10/27)\rho$. For either intercept choice the two integrals sum to less than 4.
\item In row 0 with $x<1/2$ the per-intensity mean $x+\ee^{-x}-1-\ee^{-1-a}\le-(1-x)/4$ by convexity and the endpoint inequalities. For $x\ge1/2$ it is $-(1-x)$. In both ranges $h_0\le-(1-x)/4$ (in the second, $(1+a-x)^2/(2x)\le9/16$). Extending to $[0,1]$ and $[0,\infty)$ bounds variance by $(1/3+1/2)\rho$. The integral is below 2.
\item Row 1 is centered with $h_1\le0$ and variance below $2\rho$. Its integral is at most $\sqrt{2\rho}/4$, hence at most $1/\sqrt u$ after exponential averaging.
\end{itemize}
The outer integrand is bounded in total by
\[
 \ee^{-u}\sum_{i=0}^3p_i u^i
 \left\{\frac2{(i+1)!}+\frac{4+4u+\sqrt u}{(i+2)!}\right\}.
\]
For $u<2^{-15}$ the sum is below $4.01$. For $u\ge16$ replace $\sqrt u$ by $u$. Integration of the four terms divided by $\ee^{-16}$ gives coefficients $93/2,270,14155/12,41377/10$. The bounds $p_0<4/5,p_1<1/5,p_2<1/40,p_3<1/300$ give a sum below 135. We retain the looser upper bound $316.5$. Thus discarding the two outer tails costs at most $4.01/2^{15}+316.5\ee^{-16}$.

\subsection{Height quadrature}
For fixed $\rho$ and either intercept in rows 2 and 3, the expected positive part is convex in $x$. In rows 0 and 1 the actual $\E_s C_c$ is convex after adding $\ee^{-x}$. To see this, write the quantity inside the positive part as
\[
 F_x=h(x)+\sum_i f_0(w_i)+\eta\sum_i\ind_{\{w_i<x\}},\qquad \eta=\pm1 .
\]
Within a row the derivative of $\E(F_x)_+$ almost everywhere is
\[
 h'(x)\Pp(F_x>0)+\lambda(x)\E\big[(F_x+f_0(x)+\eta)_+-(F_x+f_0(x))_+\big].
\]
Integrate the ordinary derivative between jumps and compensate at crossings. The bounded range has finitely many crossings almost surely, with bounded jumps and integrable count, giving absolute continuity. Here $\lambda=\rho$ or $\lambda_s$. In row 2 the intercept is affine increasing, $\eta=1$, and $F_x,f_0(x)=-P(x)$ increase weakly. In row 3 the intercept is decreasing convex, $\eta=-1$, and $F_x,f_0(x)=P(x)$ decrease weakly. Both derivative terms are nondecreasing in each case. In rows 0 and 1 use $\eta=1$ and nondecreasing $\lambda_s$ for the second term. After adding $\ee^{-x}$ the first becomes $\Pp(F_x>0)-\ee^{-x}\Pp(F_x\le0)$, again nondecreasing.

With $L_0=48$, bound each integral by the trapezoid sum with mesh $1/L_0$, in $z$ for row 1. The extra trapezoid error for the exponential is bounded by $(1+a)/(12L_0^2)$ in total since its second derivative is at most one in the respective variables and the retained mass is bounded by the original time mass. Now use the homogeneous comparisons at the nodes.

\subsection{Outer quadrature}
Subdivide each $[2^i,2^{i+1}]$, $-15\le i\le3$, into eight equal intervals to get 153 nodes. On adjacent nodes $\alpha,\beta$ replace $\ee^{-u\rho}$ in \eqref{mix} by its chord. At $\alpha$ the contribution to the weight $b_{j,l}$ is
\[
 \frac{l!}{(j+l+1)!\,\alpha^{l+1}}\int_\alpha^\beta
 \frac{\beta-u}{\beta-\alpha}u^{j+l+1}\ee^{-u}\dd u ,
\]
with the other linear factor and $\beta^{l+1}$ at $\beta$. Evaluate by $\int_t^\infty u^h\ee^{-u}\dd u=h!\,\ee^{-t}\sum_{k=0}^h t^k/k!$. Define the three weight vectors
\[
 w=\sum_{i=0}^3 p_i b_{i,0},\qquad
 g=\sum_{i=0}^3 p_i b_{i+1,0},\qquad h=\sum_{i=0}^3 p_i b_{i,1}.
\]
Rows 0 and 1 use $w$ and $g$, and rows 2 and 3 use $g,h$ with the two intercepts respectively.

\section{Finite verification of the lower inequality}
\subsection{Discretizing jumps}
Set $B=24$. Round each jump independently to one of the two adjacent multiples of $1/B$ with probabilities preserving its conditional mean. Jensen increases the expected positive part. One can first truncate heights, then pass to the limit by absolute integrability. For nonnegative jump magnitude $p(w)$ set $I(t)=\int(p(w)-t)_+\dd w$ over its specified range. The rate per unit intensity of a nonzero rounded magnitude $j/B$ is
\begin{equation}\label{rate}
 B\left[I((j-1)/B)-2I(j/B)+I((j+1)/B)\right],\quad 1\le j\le B.
\end{equation}
Indeed the corresponding pointwise second difference gives the marking probability. The counts for different marks are independent Poisson variables. Also replace $-\rho\mu_z$ in row 1 by $-1/B$ times an independent Poisson count with mean $\rho B\mu_z$, again using convexity.

To integrate $P$ or $U$, use $A(y)=\int_0^yP(w)\dd w$, equal to $y-y^2/6$ for $y\le2$ and $2-4/(3y)$ otherwise. The inverse of $P$ at positive $t$ is $3(1-t)$ for $t\ge1/3$ up to one, and $2/\sqrt{3t}$ below $1/3$. For $P$ on $[x,\infty)$ use $2-A(x)$ at zero. For $1-\ee^{-w}$ on $[0,x]$ use $(1-t)(x+\log(1-t))+\ee^{-x}-(1-t)$ if $x>-\log(1-t)$, and zero otherwise. For $\ee^{-w}$ on $[x,\infty)$ use $\ee^{-x}-t-t(-\log t-x)$ if $0<t<\ee^{-x}$, with value $\ee^{-x}$ at zero and zero for $t\ge\ee^{-x}$.

Round rates for positive jumps upwards and for negative jumps downwards, clipping at zero. Round intercepts upwards. The common mesh is $2^{-44}$. Coupling by adding or deleting Poisson points ensures upper bounds. Write $\lambda_j$ for the resulting rate at signed displacement $j/B$, $\Lambda=\sum_j\lambda_j$, $\lambda_0=0$, and $S_\rho$ for the compound sum.

\subsection{An upper solution by exact residuals}
Let $T_l$ be a sum of $l$ independent exponentials of rate $u$, independent of the jumps. Define $T_0=0$ and $G_l(i)=\E(i/B+S_{T_l})_+$. For $l=1,2$, conditioning on the first jump or exponential clock gives
\begin{equation}\label{system}
 (u+\Lambda)G_l(i)=uG_{l-1}(i)+\sum_j\lambda_j G_l(i+j).
\end{equation}
Choose the least nonnegative power of two $f$ satisfying
\[
 \sum_j\lambda_j\left\{\frac{j}{Bf}+\frac{j^2}{B^2f^2}\right\}\le u/2.
\]
As $\ee^t-1\le t+t^2$ for $|t|\le1$, we have $\E\exp(S_{T_l}/f)\le2^l\le4$. Set $M_0=12Bf$. Outside the computation interval use
\[
 G_l(i)\le\begin{cases}
 f/10^5,&i<-M_0,\\
 i/B+2f,&i>M_0 .
 \end{cases}
\]
These follow from $x_+\le f\exp(x/f-1)$ and $4\ee^{-13}<10^{-5}$, using $(i/B+x)_+\le i/B+x_+$ on the right.

Let $b_i$ upper bound the previous level, starting with $(i/B)_+$ rounded upwards. A floating-point band solve proposes nonnegative values $d_i$ on the mesh, with the stated upward-rounded boundary values outside. Compute exactly
\[
 \delta=\frac1u\max_{|i|\le M_0}\left[
 u b_i+\sum_j\lambda_j d_{i+j}-(u+\Lambda)d_i
 \right]_+.
\]
Adding the upward rounding of $\delta$ at every interior site makes the left side of \eqref{system} at least the right side. Any positive maximum of the true solution minus this array must be interior and would be multiplied by $u+\Lambda$ on the left, versus at most $\Lambda$ on the right. This is impossible. On level two use the \emph{corrected} first array as source. Between mesh points use linear interpolation from above by convexity in the intercept.

\subsection{Arithmetic and totals}
The file \texttt{dual\_table.py} uses rational arithmetic. For $\ee^{-x}$ on $[0,16]$ use the degree 48 Taylor polynomial at $x/16$ for the negative exponential. Round down on the $2^{-152}$ grid and square four times rounding down at each step. Since $1/49!<2^{-200}$ and each squaring amplifies errors by at most two, the error is below $2^{-146}$ (the initial downward rounding gives a value at most one). For logarithms double the argument into $[1/2,1]$ and use 50 terms of $2\operatorname{atanh}((x-1)/(x+1))$. With argument magnitude at most $1/3$ and at most 11 errors combined, the error is below $2^{-151}$. Square roots are rounded down by integer square root on the $2^{-152}$ grid.

These errors affect each hinge integral by less than $2^{-142}$. Moving an endpoint affects a bounded hinge by at most its displacement. If the test against $\ee^{-x}$ has the wrong sign at $t\ge1/24$, the logarithmic endpoint moves by at most $48\cdot2^{-146}$ and the integrand there is itself bounded by $2^{-146}$. In \eqref{rate}, the intercepts and the drift coefficient, a margin of $2^{-120}$ before the final directed roundings suffices.

For time weights, let $P_*= \sum_{i=0}^{125}t^i/i!$ and $U_*=t^{126}/[126!(1-t/127)]$. For $0\le t\le16$, bound $\ee^{-t}$ between $1/(P_*+U_*)$ and $1/P_*$. Round outwards to $2^{-192}$ and evaluate the weight integrals by rational arithmetic with directed endpoints. Round the three mixed weights upwards on the $2^{-60}$ grid.

There are $49,13,49,289$ height nodes in the four rows. The 153 outer rates require 112,914 systems and 129,951,954 interior residuals. The maximum $f$ is 256. The supplied Python implementation uses arbitrary precision integers for residuals. It checks ranges before holding the rounded solutions in fixed-width arrays. The four upward-rounded sums after trapezoid weights have denominator $2L_0\cdot 2^{44}=1688849860263936$. The following numerators record two implementations of the band proposals and residual checks:
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule Row & Python verification & Earlier C++ verification\\
\midrule
0&11721565225496&11721565225563\\
1&12421953920241&12421953920241\\
2&100503954742429&100503954742739\\
3&45592258306237&45592258306903\\
\bottomrule
\end{tabular}
\end{center}
The two calculations use the same jump and time data. Only the supplied Python calculation is needed. Different proposals can yield different valid numerators. Using even the larger totals, adding $4\ee^{-9}/9$, $4.01/2^{15}+316.5\ee^{-16}$ and $5/(48\cdot48^2)$ gives
\[
 L(2.231)+M\le0.10106022377410,\qquad
 v\ge 7/3-0.10106022377410>2.23227310955923
\]
by \eqref{lower}. In particular the initial strict comparison at $2.231$ holds.

\section{A full-history rule evaluated by height}
\subsection{Definition and order of arrivals}
Set $M_1=768$, $Y=57$. For each height $y$, let $d(y)$ be a positive integer and put $\pi_y(j)=\min(M_1,j+d(y))$. A table gives rejection cutoffs $s_j(y)\in[0,1)$ nondecreasing in both $j$ and $y$. At $(t,y)$ calculate
\[
 j=\min\left(M_1,\sum_{\text{earlier }(u,z):\, z<y}d(z)\right)
\]
and accept precisely when $t\ge s_j(y)$. The index depends on the present height and is recomputed from the full history. The 769 indices are states for computing the risk.

All cutoffs are zero below height 1. On $[1,Y]$ the file \texttt{sum\_rule.json} gives nodes in units of $10^{-4}$ under \texttt{heights}, node cutoffs in units of $10^{-7}$ under \texttt{times}, and the value of $d$ on each interval under \texttt{jump}. Interpolate cutoffs linearly and use the right interval's jump at shared endpoints. For $y>Y$ put $s_j(y)=1-2/y$. Use $d=1$ outside the tabulated range. The check verifies both monotonicities, including the transition at $Y$. Before each horizon less than one only a bounded strip matters. The admissible region above $Y$ has infinite area as time tends to one, so selection is almost sure.

\begin{lemma}\label{order}
At any fixed time $t<1$, order earlier points by height $z_1<z_2<\cdots$, with arrival times $t_i$. For $z_i$ calculate $j_i$ from \emph{all} lower past points, including ones arriving after $t_i$ but before $t$. Survival to $t$ is equivalent to $t_i<s_{j_i}(z_i)$ for every $i$.
\end{lemma}
\begin{proof}
The actual earlier index is no greater than $j_i$, proving necessity. Conversely if the displayed comparisons hold but an arrival at $z_i$ passes its actual acceptance cutoff, a lower point must arrive later. Choose the lowest such $z_l$. All lower points than $z_l$ arrived before $t_i$, so $j_l$ is at most the index actually available at $z_i$. Monotonicity gives $s_{j_l}(z_l)\le t_i<t_l$, a contradiction. Only finitely many points occur below any finite height.
\end{proof}
Conditional on past heights, their times are independent uniform on $[0,t]$. The lemma replaces chronological constraints by pointwise interval constraints.

\subsection{Eliminating high past points}
At height $y$, integrate over $0<z_1<\cdots<z_k<y$ with $j_1=0$, $j_{i+1}=\pi_{z_i}(j_i)$. For each final index $j$ define $P_j(y)$ by summing over $k$ the integrals of $\prod_{i=1}^k s_{j_i}(z_i)\dd z_1\cdots\dd z_k$ with $j_{k+1}=j$. Weighting by $k+1$ or by $\sum_i z_i$ gives $K_j,C_j$ respectively. The empty sequence contributes one to $P_0,K_0$ only. On vectors put $(T_yU)_l=\sum_{j:\pi_y(j)=l}s_j(y)U_j$. Adding the highest point gives
\begin{equation}\label{dyn}
 P'=T_yP,\quad K'=T_y(K+P),\quad C'=T_y(C+yP).
\end{equation}
The scalar tail $P(w)$ used previously is no longer in use. The initial values are $P_0(0)=K_0(0)=1$ and otherwise zero. Derivatives hold almost everywhere.

For fixed $t>0$ let $D_j(t,y)$ be $\exp(-ty)$ times the probability that all higher past points pass the survival comparisons starting from index $j$. When $t\le s_j(y)$ this is $\exp(-ty)$ by monotonicity. Integrating over the first higher point gives
\[
 D_j(t,y)=\int_y^\infty\min(t,s_j(z))D_{\pi_z(j)}(t,z)\dd z.
\]
For $R_j=\exp(-ty)-D_j$, using $R_{\pi_y(j)}=0$ if $t\le s_j(y)$ gives
\[
 \partial_y R_j=-s_j(y)R_{\pi_y(j)}-(t-s_j(y))_+\exp(-ty).
\]
At acceptance $t\ge s_j(y)$, all lower past points have cutoffs at most $t$ in Lemma~\ref{order}. The Poisson factor $\exp(-ty)$ is included in $D_j$. The conditional rank is $1+k+(1-t)y$, so Poisson summation gives
\begin{equation}\label{raw}
 \E R_\pi=\int_0^\infty\sum_j\int_{s_j(y)}^1[K_j+(1-t)yP_j]D_j(t,y)\dd t\dd y.
\end{equation}

Set $U=yK-C$, $V=y^2P/2$. Then $U'=K+T_yU$, $V'=yP+T_yV$ by \eqref{dyn}. Differentiate the inner product of $U+(1-t)V$ with $R$ in $y$. The transfer terms cancel. At zero $U,V$ vanish, while for fixed $t<1$ the vector $R$ vanishes for large $y$. Hence
\[
 \int_0^\infty\sum_j[K_j+(1-t)yP_j]R_j\dd y
 =\int_0^\infty\sum_j[U_j+(1-t)V_j](t-s_j(y))_+\ee^{-ty}\dd y .
\]
Here $R_j$ vanishes below the cutoff. All split terms are integrable: with $J(y)=\int_0^y\max_j s_j(z)\dd z$ we have $\sum P_j\le\ee^{J(y)}$, $\sum K_j\le(1+J(y))\ee^{J(y)}$, $\sum C_j\le y\sum K_j$. Beyond $Y$, $J(y)=y-2\log y+O(1)$, time integration has length $2/y$ and $\ee^{-ty}\le\ee^{2-y}$. Thus even the integrand with $D_j$ replaced by $\exp(-ty)$ in \eqref{raw} is $O(y^{-2})$ after time integration.

Let $B=\ee^{-y}P$, $Z=\ee^{-y}C$, $\bar K=\ee^{-y}K$ and $a_j=y(1-s_j(y))$. The previous scalar mesh parameter $B$ is no longer needed. Substitute the inner-product identity into \eqref{raw}, set $v'=(1-t)y$, and use
\[
 \int_0^a\ee^x(1-a+x)\dd x=a,\qquad
 \int_0^a\ee^x x(1-(a-x)/2)\dd x=\frac a2(\ee^a-1).
\]
The resulting density in height is
\[
 \sum_j\left[(1-s_j)\bar K_j+\frac{1-s_j}{2}(\ee^{a_j}-1)B_j+
 \frac{\ee^{a_j}-1-a_j}{y^2} Z_j\right].
\]
Now $(\sum\bar K_j)'=-\sum(1-s_j)\bar K_j+\sum s_jB_j$, with sum one initially and zero at infinity. Writing $J_2(a)=(\ee^a-1-a)/a^2$, $J_2(0)=1/2$, gives
\begin{equation}\label{risk}
 \E R_\pi=1+\int_0^\infty\sum_j\left[
 \left(s_j+\frac{1-s_j}{2}(\ee^{a_j}-1)\right) B_j+(1-s_j)^2J_2(a_j)Z_j\right]\dd y.
\end{equation}
Only $B'=-B+T_yB$ and $Z'=-Z+T_y(Z+yB)$ are needed.

On $[0,1]$ the initial one plus the integral is $1+\ee^{-1}/2$ and $B_0(1)=\ee^{-1}$, with all other components zero. Denote sums by superscript $\Sigma$. For $y\ge Y$,
\[
 B^\Sigma(y)=(Y/y)^2B^\Sigma(Y),\quad
 Z^\Sigma(y)=(Y/y)^2\left[Z^\Sigma(Y)+B^\Sigma(Y)((y^2-Y^2)/2-2(y-Y))\right].
\]
With $E=\ee^2-1$, the remaining integral from $Y$ to infinity is
\begin{equation}\label{tail}
 B^\Sigma(Y)\left[Y-1+\frac E2+\frac{(E-2)(Y-1)}3\right]
 +Z^\Sigma(Y)\frac{E-2}{3Y}.
\end{equation}

\section{Certifying the policy risk}
On a cell $y=l+du$, $0\le u\le1$, $0<d\le1/2$, the index update is fixed. Multiply $B,Z$ by $\ee^{du}$ and denote the results by $b,c$. In variable $u$ we get
\[
 b'=dT_y b,\qquad c'=dT_y(c+(l+du)b).
\]
Each transfer coefficient is linear with nonnegative coefficients. Recursive integration gives nonnegative power series. Initial componentwise upper bounds propagate as upper bounds. Round upwards with denominator $10^{26}$ and keep degrees zero through 33.

Group iterated integrals by the number $j$ of transfers. Terms have degree at most $2j+1$ since each transfer provides an integral and a linear factor, with at most one additional linear factor for the contribution from $b$ to $c$. Thus the omitted terms come from $j\ge17$. Each index has one successor with multiplier at most one. For initial totals $B_0^\Sigma,Z_0^\Sigma$ the two totals of group $j$ are bounded by
\[
 \frac{d^j}{j!}B_0^\Sigma,\qquad
 \frac{d^j}{j!}\{Z_0^\Sigma+j(l+d)B_0^\Sigma\}.
\]
This follows by integrating over the ordered simplex. For $j\ge17$ each sum is bounded by four times its expression at $j=17$ with $d^{17}$ replaced by $2^{-17}$. Add this total remainder to the constant coefficient of each component.

For every cell the code checks $0\le a=y(1-s_j)\le6$. Here
\[
 J_2(a)\le\sum_{k=0}^{22}\frac{a^k}{(k+2)!}+\frac{2a^{23}}{25!}
\]
since consecutive tail ratios are at most $6/26$. Evaluate from high degree down, multiplying by $a$ and adding constants. Round coefficients upward on the $10^{-26}$ mesh after each step. Even for negative coefficients this increases the polynomial on $[0,1]$, and multiplication by $a(u)\ge0$ preserves order. Use $\ee^a-1=a+a^2J_2(a)$ in \eqref{risk}. The remaining $\ee^{-du}$ is bounded above by its degree 24 Taylor polynomial. Integrate the product termwise exactly, multiply by cell length and round up. Use the same exponential bound to start the next cell. In \eqref{tail} bound $E$ by the first 39 positive-degree terms plus twice the degree 40 term. The 241-cell calculation, rounded up to 13 decimal places, yields
\[
 v\le\E R_\pi\le2.3127350390849,
\]
completing the second inequality.

\paragraph{Reproduction.}
From the ancillary directory, run
\begin{verbatim}
python -B lower.py
python -B sum_verify.py --plain
\end{verbatim}
The first uses NumPy and SciPy with Python 3.10 or later. The table, weight and solver programs are \texttt{dual\_table.py}, \texttt{time\_weights.py} and \texttt{lower.py}. The reference run used NumPy 2.4.4 and SciPy 1.17.1. The second command uses only the standard library and the supplied integer rule. Removing \texttt{--plain} permits optional python-flint acceleration. These programs check the finite numerical parts under the analytic reductions in the paper.


\begingroup\small
\begin{thebibliography}{9}\setlength{\itemsep}{1pt}
\bibitem{bf} F.\,T. Bruss and T.\,S. Ferguson (1993). Minimizing the expected rank with full information. \emph{Journal of Applied Probability} 30, 616--626. \href{https://doi.org/10.1017/S0021900200044351}{DOI}.
\bibitem{gnedin} A.\,V. Gnedin (2007). Optimal stopping with rank-dependent loss. \emph{Journal of Applied Probability} 44, 996--1011. \href{https://arxiv.org/abs/0705.2976}{arXiv:0705.2976}.
\bibitem{mt} mt0-svg (2026). The value of Robbins' problem is larger than 2. \href{https://doi.org/10.5281/zenodo.24184136}{Zenodo 24184136}.
\bibitem{meng} W. Meng (contributor, 2026). Numerical bounds for the limiting value of Robbins' problem: truncated dual martingales and control-variate policy iteration. \href{https://hexagonmath.org/abs/2611.01462v1}{Hexagon 2611.01462v1}.
\bibitem{maz} C. Mazzella (2026). Improving on memoryless rules in Robbins' problem, with simulation-based bounds on its value. \href{https://doi.org/10.5281/zenodo.24750111}{Zenodo 24750111}.
\end{thebibliography}
\endgroup
\end{document}